%% file: main.tex
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[hmargin=27mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{accsupp}
\hypersetup{
  pdftitle={Strong normalization for the K-extension of arbitrary pure type systems},
  pdfauthor={Francisco R. Villatoro}
}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{proposition}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}
\newtheorem{exa}[thm]{Example}
\newcommand{\WN}{\mathsf{WN}}
\newcommand{\SN}{\mathsf{SN}}
\newcommand{\Ktag}{\mathsf{K}}
\newcommand{\keepop}{\mathsf{keep}}
\newcommand{\ep}[1]{\lvert #1\rvert}
\newcommand{\hexp}{\mathsf{e}}
\newcommand{\cfree}{\mathsf{c}}
\newcommand{\Kraw}{P^{\Ktag}}
\newcommand{\Kbin}{P^{\kappa}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}\vspace{.65em}
    {\large\lineskip .5em\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}}
\makeatother
\title{Strong normalization for the K-extension\\of arbitrary pure type systems}
\author{Francisco R. Villatoro\\[3pt]
{\small Escuela de Ingenierías Industriales, Universidad de Málaga}\\
{\small 29071 Málaga, Spain}\\
{\small Corresponding author: \href{mailto:frvillatoro@uma.es}{frvillatoro@uma.es}
\quad\textbar\quad \href{https://orcid.org/0000-0003-4314-6213}{ORCID 0000-0003-4314-6213}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Barthe's K-extension of a pure type system adds a constant that takes two independently typed arguments and returns the first. A reduction sequence may continue computing inside the second argument for as long as it is retained. We prove that system-wide weak normalization of the ordinary calculus implies strong normalization of the extension for arbitrary specifications, including nonfunctional axioms and product rules. The proof lifts the profile construction for ordinary normalization to reducibility candidates whose realizers carry both arguments and whose dependent indices are ordinary terms. A separate adequacy theorem translates each historical typing judgment into a binary presentation and reflects every one-step reduct of its expanded terms, including steps in annotations and in discarded arguments. Ordinary strong normalization therefore implies strong normalization of the applicative K-extension. The proofs are formalized in Lean.
\end{abstract}
\section{Introduction}\label{sec:intro}
In a pure type system, a term of type $A$ and a term of type $B$ need not determine an admissible function space from $B$ to $A$. Nevertheless, one may add a constant satisfying
\[
 \frac{\Gamma\vdash m:A\qquad\Gamma\vdash n:B}
      {\Gamma\vdash\Ktag\,m\,n:A}
 \qquad\qquad (\Ktag\,m)\,n\longrightarrow_\kappa m .
\]
The rule admits a contraction regardless of the types of its arguments. Its interaction with substitution is the difficulty. Substituting a term for $x$ in $\Ktag\,y\,(x\,x)$ places it twice inside a branch that can either disappear at once or support further computation. A proof that every reduction terminates must account for both possibilities.

Barthe introduced the K-rules in a study of definitions, subsets and quotients~\cite{Barthe1995}. His conjecture asks whether strong normalization of a pure type system is preserved on adjoining K (see~\cite[p.~148]{Sorensen1997} and~\cite[\S6, p.~360]{BHS2001K}). He subsequently reduced this question, for functional specifications, to the ordinary Barendregt--Geuvers--Klop conjecture~\cite{Barthe1998}. Functionality requires each axiom and each pair of input sorts of a product rule to have at most one output sort.

Write $\WN_\beta(P)$ for weak normalization of every legal expression in every valid context of the ordinary PTS $P$. Geuvers formulated the ordinary weak-to-strong conjecture for both $\beta$ and $\beta\eta$~\cite[Conj.~8.1.2]{Geuvers1993}. An intermediate result of Mull~\cite[Theorem~47]{MullTYPES2023} transfers the ordinary implication from an irrelevancy-reduced specification to the original tiered PTS. In September 2026, OpenAI~\cite[Theorem~1]{OpenAI2026} proved that $\WN_\beta(P)$ implies $\SN_\beta(P)$ for every pure type specification, including reduction inside annotations. Combined with Barthe's reduction, this already settles the K-conjecture for functional specifications. We prove the following theorem even when both the axiom and product relations have multiple outputs.
\begin{thm}[K-normalization]\label{th:main}
For every pure type specification $P$, if $\WN_\beta(P)$ holds, every legal expression of the applicative K-extension $\Kraw$ is strongly normalizing for full $\beta\kappa$-reduction. In particular, adjoining K preserves system-wide strong normalization.
\end{thm}
The extension has a raw constant: partial applications are available to raw equality even though the typing rules introduce K only with two arguments. The result includes open expressions, both sides of a typing judgment, and reduction in annotations of products and abstractions.

The first part of the proof concerns a binary constructor $\keepop(m,n)$ with its own intrinsic typing judgment. Erasing the second argument projects a marked type to an ordinary type. This projection retains the ordinary graph of sort profiles from~\cite{OpenAI2026}. We generalize the interpretations on that graph so that an application is tested on a marked argument $n$ while its dependent result is indexed by the erasure of $n$. A typed expansion lemma controls the second branch against a whole argument stack. We use OpenAI's exclusion of a configuration of ordinary sort profiles under system-wide weak normalization~\cite[Proposition~59]{OpenAI2026}. Because every profile is computed after erasure, the exclusion still applies while the candidates themselves control reduction in both branches. This gives the equivalence
\begin{equation}\label{eq:central}
       \WN_\beta(P)\quad\Longleftrightarrow\quad\SN_{\beta\kappa}(\Kbin).
\end{equation}
The second part concerns the presentation used to state the conjecture. We construct the compression of each legal applicative term and prove exact one-step correspondence on the image of the binary syntax. Equality premises can run through raw terms outside that image. We handle those premises by a separate interpretation on the entire raw language. This interpretation is needed only for equality and requires no product rule in $P$.

A close precedent for the binary constructor is the memory wrapper $t\{s\}$ of Barenbaum and Sottile~\cite[Definitions~1 and~8, Proposition~10]{BarenbaumSottile2023}. It has the type of $t$ whenever $s$ is typable, and their contextual forgetful step is exactly $t\{s\}\to t$. Their main reduction stores a copy of the argument at each contraction and their decreasing measures use simple types. Barenbaum, Ronchi Della Rocca and Sottile~\cite[Definition~3.14 and Lemma~3.18]{BarenbaumEtAl2025} use memory and forgetting in a system of idempotent intersection types. For a dependent product in the present setting the second branch of a mark can reduce while the type of an application depends on the argument. The proof of~\eqref{eq:central} must therefore control full reduction of that argument and also determine the ordinary term used to instantiate the codomain.

\section{The two presentations}\label{sec:calculi}
Fix a specification $P=(S,\mathcal A,\mathcal R)$ with a set of sorts $S$, an axiom relation $\mathcal A\subseteq S^2$ and a product relation $\mathcal R\subseteq S^3$. The ordinary expressions are variables, sorts, applications, abstractions $\lambda x:A.b$, and products $\Pi x:A.B$. We take expressions up to renaming of bound variables. Substitution is capture avoiding, including in annotations. A valid context is a finite sequence of distinct declarations, each of whose types inhabits a sort in its prefix. An expression $m$ is \emph{legal} in $\Gamma$ if for some $A$ either $\Gamma\vdash m:A$ or $\Gamma\vdash A:m$. For a reduction $\rho$, $\WN_\rho$ means existence of a finite path to a $\rho$-normal form and $\SN_\rho$ means accessibility for the successor relation. We use the same symbols on a system when the assertion holds for every legal expression in every valid context.

\begin{figure}[t]
\centering\small
\BeginAccSupp{Alt={Eight typing rules cover axioms, variables, weakening,
product formation, abstraction, application, conversion and the binary mark.
The mark takes two independently typed arguments and has the type of the first.}}
\[
\begin{gathered}
\frac{(s,t)\in\mathcal A}{\varnothing\vdash s:t}
\qquad
\frac{\Gamma\vdash A:s}{\Gamma,x:A\vdash x:A}
\qquad
\frac{\Gamma\vdash m:B\quad\Gamma\vdash A:s}
     {\Gamma,x:A\vdash m:B}
\\[7pt]
\frac{\Gamma\vdash A:s_1\quad\Gamma,x:A\vdash B:s_2\quad(s_1,s_2,s_3)\in\mathcal R}
     {\Gamma\vdash\Pi x:A.B:s_3}
\\[7pt]
\frac{\Gamma,x:A\vdash b:B\quad\Gamma\vdash\Pi x:A.B:s}
     {\Gamma\vdash\lambda x:A.b:\Pi x:A.B}
\qquad
\frac{\Gamma\vdash f:\Pi x:A.B\quad\Gamma\vdash a:A}
     {\Gamma\vdash f\,a:B[a/x]}
\\[7pt]
\frac{\Gamma\vdash m:A\quad\Gamma\vdash B:s\quad A\simeq B}
     {\Gamma\vdash m:B}
\qquad
\frac{\Gamma\vdash m:A\quad\Gamma\vdash n:B}
     {\Gamma\vdash\keepop(m,n):A}
\end{gathered}
\]
\EndAccSupp{}
\caption{Typing of the binary presentation. Variables added to a context are fresh. For the ordinary PTS omit the last rule and take $\simeq$ to be $\beta$-equality. In the binary presentation use $\beta\kappa$-equality. In the applicative presentation replace $\keepop(m,n)$ by $(\Ktag\,m)\,n$ and allow a $\beta$-equality or a $\kappa$-equality at each conversion.}\label{fig:rules}
\end{figure}

\paragraph{Binary marks.}
The grammar of $\Kbin$ adds $\keepop(m,n)$. Its reduction combines the ordinary $\beta$-contraction with $\keepop(m,n)\to_\kappa m$, closed under all term constructors. In particular a step in $n$ gives a step in $\keepop(m,n)$. Erasure $\ep{-}$ is the homomorphism on ordinary constructors satisfying $\ep{\keepop(m,n)}=\ep m$. Write $\iota$ for the inclusion of ordinary terms. Both maps act pointwise on contexts. The two branches are typed independently in Figure~\ref{fig:rules}; the judgment imposes no relation between their types.
\begin{lem}[Erasure and conservativity]\label{lem:erase}
A marked derivation erases to an ordinary derivation, and an ordinary derivation embeds into the marked system. Each raw marked term $m$ reduces to $\iota\ep m$. For raw marked $a,b$,
\[
       a=_{\beta\kappa}b\quad\Longleftrightarrow\quad
       \ep a=_{\beta}\ep b .
\]
\end{lem}
\begin{proof}
Erasure commutes with substitution by induction on expressions. Each marked step either erases to an identity or projects to a single ordinary step. For reachability of $\iota\ep m$, erase recursively under constructors and use the root $\kappa$-step for a mark. If the erasures are convertible, embed their ordinary conversion and join its endpoints to $a$ and $b$ by these erasing reductions. Induction on either typing derivation now gives the two typing claims, including at conversion; erasure of the mark rule retains the first premise.
\end{proof}
It follows that ordinary system-wide WN suffices for marked WN, by erasing first and then following an ordinary normalizing path. Strong normalization requires additional information.

\begin{exa}[A diverging discarded branch]\label{ex:raw}
In raw syntax put $d=\lambda x:s.\keepop(s,x\,x)$ and $w=d\,d$. Then $w\to\keepop(s,w)\to s$. Continuing the first reduction inside each new right branch instead gives an infinite sequence. The erasure $(\lambda x:s.s)(\lambda x:s.s)$ is strongly normalizing, as are the erasures of the proper subterms of $w$. Thus even checking the erasures of all the original subterms does not by itself certify strong normalization. The example concerns raw syntax. Typability of the marked expression is a hypothesis of Theorem~\ref{th:main}.
\end{exa}

\paragraph{The applicative constant.}
The grammar of $\Kraw$ adds the constant $\Ktag$. We write application left associatively. The two head rules are ordinary $\beta$ and $(\Ktag\,m)\,n\to_\kappa m$. Their compatible closures are taken separately, and a run may use either kind of step. The histories in a conversion premise are raw: a $\beta$- or $\kappa$-equality is a zigzag of the indicated kind. More than one conversion may appear in a derivation, each with a typeable target type. There is no axiom assigning a type to the bare constant. Figure~\ref{fig:rules} with the indicated replacements defines the judgment $\Gamma\vdash_H r:T$ with variable classes omitted. Section~\ref{sec:name-classes} reinstates the historical side conditions on names. The ordinary specification always has the same sorts, axioms, and product triples on both sides of the preservation theorem.
\input{adequacy}

\input{semantics}
\input{discussion}
{\raggedright\input{bibliography}\par}
\end{document}

%% file: adequacy.tex
\section{Adequacy for the applicative K-extension}\label{sec:adequacy}

The ordinary occurrence of an application in a derivation must be distinguished from the two applications in the conclusion of K-introduction. The following translation makes that distinction through the shape of the term. Let $\hexp$ commute with variables, sorts, application, abstraction and product, and put
\[
  \hexp(\keepop(m,n))=(\Ktag\,\hexp(m))\,\hexp(n).
\]
A raw applicative expression is \emph{saturated} if it is in the image of $\hexp$. Thus $((\Ktag\,u)\,v)\,w$ is saturated if $u,v,w$ are, whereas $\Ktag$ and $\Ktag\,u$ by themselves are prefixes. A saturated expression can contain either prefix as a strict subexpression.

Felicissimo's computational adequacy theorem for an encoding of functional explicit PTSs in Dedukti relates source terms to classes of target terms and characterizes multi-step reduction between images~\cite[Theorem~27]{Felicissimo2022}. Inverting a framework step can leave the decoded term unchanged~\cite[Proposition~18]{Felicissimo2022}. To transfer strong normalization here we need information about the first step of an arbitrary raw reduction from an expansion. Theorem~\ref{th:step} identifies its successor as the expansion of a unique binary reduct.

\begin{lem}[Recognition and substitution]\label{lem:parse}
There is a partial function $\cfree$ on raw applicative expressions such that
$\cfree(r)=m$ exactly when $r=\hexp(m)$. Expansion commutes with renaming and simultaneous substitution.
\end{lem}
\begin{proof}
Parse each subexpression into one of four states: a complete binary term, the bare constant, a unary prefix carrying its complete argument, or failure. Application to a complete argument takes the first three states respectively to binary application, the unary prefix and a complete mark. Other applications fail. Both children of each binder must parse as complete. An induction on $m$ shows that parsing $\hexp(m)$ yields $m$. In the opposite direction, an induction on $r$ reconstructs $r$ from any non-failing state, by rebuilding a constant or a prefix in the two intermediate cases. This proves the characterization and injectivity. For substitution, map each variable image under $\hexp$. This map commutes with shifting the substitution under a binder and with building the two applications of a mark. Structural induction now proves the substitution equation.
\end{proof}

\begin{thm}[One-step adequacy]\label{th:step}
For every binary step $m\to n$ there is a historical step $\hexp(m)\to_H\hexp(n)$. For each raw step $\hexp(m)\to_H r$ there is a unique $n$ with $m\to n$ and $r=\hexp(n)$.
\end{thm}
\begin{proof}
For the first assertion inspect the contracted position. A head $\beta$-step uses Lemma~\ref{lem:parse} on substitution, a projection contracts a saturated K and a step in either branch uses application congruence.

For the second assertion inspect $m$ and invert the historical step. In an ordinary application $f\,a$, a head $\beta$-step forces $\hexp(f)$ to be an abstraction, hence $f$ is the corresponding binary abstraction. A head $\kappa$-step would require $\hexp(f)$ to be a unary K-prefix, which Lemma~\ref{lem:parse} excludes. A step in either child reflects by induction. For a mark the raw term is $(\Ktag\,\hexp(u))\,\hexp(v)$. A head step projects to $\hexp(u)$. A step inside its left child must reduce $\hexp(u)$ because the bare K and the unary prefix have no head contraction. A step in the right child reflects to a step in $v$. For products and abstractions the two congruence cases reflect in the annotation and under the binder. Variables and sorts admit no steps. Injectivity of $\hexp$ gives uniqueness of the target term; the statement concerns terms, independently of the number of derivations of a step.
\end{proof}

In particular, saturation is closed under unrestricted raw reduction. Induction on the accessibility witness for $m$ now proves accessibility of $\hexp(m)$: every raw successor has just been identified as the expansion of a binary successor. Equality requires another argument. For instance, the raw expansion $(\lambda x:q.r)\,\Ktag$ of a term $r$ closed in $x$ has a bare K as its argument and contracts to $r$. A backwards step of a conversion can leave the parser's domain.

\begin{lem}[Raw conversion on saturated endpoints]\label{lem:convbridge}
Suppose $q\in S$. If $\hexp(a)$ and $\hexp(b)$ are convertible by raw $\beta$ alone or by raw $\kappa$ alone, then $a=_{\beta\kappa}b$ in the binary presentation.
\end{lem}
\begin{proof}
On the entire raw language define $J_q$ by sending K to $\lambda x:q.\lambda y:q.x$ and interpreting the ordinary constructors homomorphically. The combinator is closed, so the interpretation commutes with substitution. Each raw $\beta$-step becomes an ordinary $\beta$-step. Each $\kappa$-contraction becomes two ordinary contractions at the corresponding position. Every zigzag in the premise therefore gives an ordinary equality between the interpretations of its endpoints. Moreover $J_q(\hexp(a))\to_\beta^*\ep a$ by structural induction, contracting the combinator in the mark case. Hence $\ep a=_\beta\ep b$, and Lemma~\ref{lem:erase} gives the conclusion.
\end{proof}
This interpretation concerns raw equality alone. Typability of $\lambda x:q.\lambda y:q.x$ in the specification is unnecessary. At each use of the lemma the conversion rule itself supplies $q$, the classifier of its target. Empty sort sets therefore require no convention.

\begin{thm}[Typing adequacy]\label{th:typing}
If $\Gamma\vdash_H r:T$, then $r,T$ are saturated and
\[
          \cfree(\Gamma)\ \vdash_\kappa\ \cfree(r):\cfree(T).
\]
Every declaration in a valid historical context is saturated and its compressed context is valid.
\end{thm}
\begin{proof}
For the formal induction extend $\cfree$ by an arbitrary value on failure. The induction simultaneously proves saturation of the subject, saturation of its type and the displayed judgment. Sorts and variables are immediate. Weakening and the type of the newest variable use renaming in Lemma~\ref{lem:parse}. Product formation uses the induction hypotheses in the two contexts. At abstraction the saturated product provided by the product premise has a saturated domain and codomain; use these to form the compressed abstraction with the declared product as type. At application invert saturation of the function's product type. The compressed result is the instantiation of its compressed codomain at the compressed argument by the substitution law. The K-introduction rule compresses to binary mark introduction with the two induction hypotheses. At conversion the old and new types are saturated by the two premises; Lemma~\ref{lem:convbridge} allows the conversion in the binary system. Finally, induct on validity of the context: every extension type is the subject of a sorted judgment over the preceding context. This proves saturation and validity and removes any dependence on the arbitrary default.
\end{proof}

\begin{cor}[Transfer of accessibility]\label{cor:transfer}
System-wide strong normalization of the binary presentation implies system-wide strong normalization of the applicative presentation.
\end{cor}
\begin{proof}
Apply Theorem~\ref{th:typing} to a witness for legality, on whichever side of the judgment the expression occurs. Apply binary strong normalization to its compression in the valid compressed context. Theorem~\ref{th:step} transfers accessibility to its expansion, which Lemma~\ref{lem:parse} identifies with the original expression.
\end{proof}

\input{colors}

%% file: colors.tex
\subsection{The historical variable convention}\label{sec:name-classes}
Barthe introduced the extension in~\cite{Barthe1995}. We use the explicit
statement by Barthe, Hatcliff and S{\o}rensen~\cite[\S6, p.~360]{BHS2001K}.
They introduce a constant $K$, derive $(K\,m)\,n:A$ from $m:A$ and $n:B$ in
the same context, and add a conversion rule for $\kappa$-equality to the
ordinary conversion rule. Their conclusion concerns the union of the two
compatible reductions on all legal expressions, including both subjects
and types~\cite[Defs.~2.2(v), 2.8 and 2.9, pp.~319--322]{BHS2001K}.

The variable supply in~\cite[Def.~2.2 and Fig.~1, pp.~319--320]{BHS2001K} consists of
pairwise disjoint denumerable sets $V_s$. The start and weakening rules that
introduce $x:A$ require $x\in V_s$ for the displayed derivation of
$\Gamma\vdash A:s$. The formation rule for $\Pi x:A.B$ has no additional
membership test. When $A$ inhabits two sorts, membership hence records a
choice for a declaration. Expressions are taken modulo ordinary
$\alpha$-conversion, as in that definition. Urciuoli~\cite{Urciuoli2025} develops the ordinary PTS metatheory in Agda using one class of variable names and multiple substitutions. Here a declaration also has to record which classifier supplied its name. We use de Bruijn indices for
expressions and a vector $C$ of name classes for the free declarations of a
judgment. A binding premise extends $C$ locally. A finite vector has distinct
representatives in the indicated stocks. Realize $V_s$ as
$\{s\}\times\mathbb N$, assign $(s,|C|)$ to the newest declaration of
$s::C$ and retain the representatives of $C$.

\begin{lem}[Variable classes]
Every valid ordinary context admits a vector of classes. For each vector
certified by the types of its successive declarations, every ordinary
judgment in that context lifts to a judgment with that vector. Consequently
both system-wide ordinary weak normalization and system-wide ordinary strong
normalization are invariant under passage between the two
presentations. Forgetting the vector in a historical K-derivation preserves
both its judgment and its reduction relation on expressions.
\end{lem}
\begin{proof}
Certify the empty vector over the empty context. To extend a certificate for
$\Gamma$ by $s$ over $\Gamma,x:A$, require a class-respecting derivation of
$\Gamma\vdash A:s$. Prove lifting by induction on the derivation with the
certificate universally quantified. At start and weakening, use the witness
in the given certificate. At product formation use the derivation for the
domain to choose the fresh local class. At abstraction, the product premise
of the abstraction supplies a domain classifier by inversion, including
through weakening and conversion. This classifier extends the certificate
for the body. The remaining rules use the same certificate in all premises.
Induction on context validity now supplies a certificate for each ordinary
context. Erasing class vectors in either calculus is an induction on the
derivation. Reduction acts on expressions and is independent of the vector.
\end{proof}
{\raggedright\noindent In the namespace \texttt{E4.Historical.Names}, the Lean declarations
\texttt{ordinary\_\allowbreak systemWN\_\allowbreak iff} and \texttt{ordinary\_\allowbreak systemSN\_\allowbreak iff}
formalize these two equivalences. The declaration
\texttt{bartheKConjecture} uses strong normalization as its hypothesis.
The corresponding declaration for weak normalization is
\texttt{bartheK\_\allowbreak of\_\allowbreak ordinaryWN}. Both retain the
historical variable convention in the hypothesis and conclusion.\par}

%% file: semantics.tex
\section{Candidates with ordinary indices and marked realizers}
\label{sec:semantic}

Write $P$ for the ordinary specification and $P^{\kappa}$ for its intrinsic
marked extension, $|m|$ for erasure, $\iota$ for the ordinary embedding,
and $A^\downarrow$ for the ordinary $\beta$-normal form of $A$ whenever
it exists. Extend this notation on untyped raw syntax by setting
$A^\downarrow=A$ when $A$ has no normal form. Assume system-wide
weak normalization of $P$. Ordinary typed
substitution followed by normalization then gives a well-defined index.
Strong normalization and typing of realizers refer to the marked system,
including reduction under binders and in both arguments of
$\mathsf{keep}$.

We use the context tower of~\cite{OpenAI2026}. A judgement in the tower
$\Omega$ has a witness in a finite stage. Stages extend one another with
coherent reindexing, and every tower type which has a sort has a variable
of that type. For marked judgements the contexts of the stages consist
of the embedded ordinary declarations. An \emph{actual type} is an
ordinary normal expression sorted in the tower, or a literal sort. This
includes a terminal sort which has no classifier. Write
$\Omega\vdash_\kappa m:\iota T$ for a marked tower judgement.

\subsection{The algebra of spine tests}

Define $\mathcal T_T=\{m\mid\Omega\vdash_\kappa m:\iota T,\
\mathsf{SN}(m)\}$. A stack $\vec a$ is tested at $T$ according
to the following two rules.
\[
 \frac{}{[]\text{ is tested at }T}
 \qquad
 \frac{n\in\mathcal T_D\qquad
       \vec a\text{ is tested at }(E[|n|/x])^\downarrow}
      {n::\vec a\text{ is tested at }\Pi x:D.E}.
\]
Write $m\,\vec a$ for left-associated application to the stack.
Let $\mathcal G_T$ consist of the $m$ with $\Omega\vdash_\kappa m:\iota T$
such that $m\,\vec a$ is strongly normalizing for every stack tested at
$T$. The empty stack gives $\mathcal G_T\subseteq\mathcal T_T$. At a
literal sort these sets coincide. Every variable of the required type
belongs to $\mathcal G_T$, since reduction in its spine can affect only
the arguments. If $h\in\mathcal G_{\Pi x:D.E}$ and $n\in\mathcal T_D$,
prepending $n$ to the remaining tested stack gives
\begin{equation}
 h\,n\in\mathcal G_{(E[|n|/x])^\downarrow}.
 \label{eq:marked-ground-app}
\end{equation}
For the typing part use intrinsic application, erase its result type
and convert to the embedding of its ordinary normal form.

\begin{definition}
A candidate at $T$ is a set $X$ between $\mathcal G_T$ and $\mathcal T_T$
satisfying the following head expansions. In each line the expression
on the right must have type $\iota T$ in the tower.
\begin{align*}
 b[n/x]\,\vec a\in X
 &\quad\Longrightarrow\quad
 ((\lambda x:D.b)\,n)\,\vec a\in X
 &&\text{if }D,b,n\text{ and all }a_i\text{ are SN},\\
 F\,\vec a\in X
 &\quad\Longrightarrow\quad
 \mathsf{keep}(F,N)\,\vec a\in X
 &&\text{if }N\text{ is SN}.
\end{align*}
\end{definition}

Both expansions hold for $\mathcal T_T$. For the first, use
well-founded induction on reductions of the components and of the
contracted spine. A root contraction gives the specified contractum.
A step under the binder or in the spine induces a reduction of the
contractum. A step in the argument can be performed in all its copies
in the contractum, including the case of zero copies. Reductions of the
annotation or of an argument with zero copies still decrease a
component. For the second expansion, induct on reductions of the
projected spine and the discarded argument. Projection gives the first
directly, and every remaining step reduces one of the two.
Intersections relative to $\mathcal T_T$ therefore give arbitrary
meets of candidates, with $\mathcal T_T$ itself as the empty meet.

\begin{lemma}[Mixed product]\label{lem:mixed-product}
Let $A\subseteq\mathcal T_D$. For each ordinary expression $q$ let
$\mathcal F(q)$ be a family of sets such that for $n\in A$ and
$X\in\mathcal F(|n|)$ the set $X$ is a candidate at
$(E[|n|/x])^\downarrow$. A candidate at $\Pi x:D.E$ is given by
\begin{equation}
 \left\{h\in\mathcal T_{\Pi x:D.E}\mid
  \forall n\in A\ \forall X\in\mathcal F(|n|),\ h\,n\in X\right\}.
 \label{eq:mixed-product}
\end{equation}
\end{lemma}
\begin{proof}
The upper bound is part of the definition. For the lower bound,
apply~\eqref{eq:marked-ground-app} and the lower bound for $X$. For
head expansion, append the particular tester $n$ to the expansion
spine. The expanded application has the required result type by
ordinary normalization of the erased dependent type. Its contractum is
in $X$ by the product test. For a $\beta$-head expansion the appended
argument is strongly normalizing since $n\in\mathcal T_D$. For a
$\kappa$-head expansion the same discarded argument $N$ witnesses the
side condition. Expansion in $X$ gives the result for this tester.
Expansion in $\mathcal T_{\Pi x:D.E}$ supplies the outer upper bound.
\end{proof}

For example, take tower variables $x:\iota D$ and $y:\iota B$.
Both $x$ and $n=\mathsf{keep}(x,\mathsf{keep}(y,y))$ belong to
$\mathcal T_D$ and select the same fiber $\mathcal F(x)$. If $n\in A$
the test requires $h\,n\in X$ at each $X\in\mathcal F(x)$. There is
a reduction $h\,n\longrightarrow h\,\mathsf{keep}(x,y)$ before the
argument projects to $x$. The dependent codomain has the same
ordinary index throughout this reduction.

\subsection{Parametrizing the component models}

For an ordinary context $\Gamma$ put
$\pi_\Gamma(A)=\{s\mid\Gamma\vdash A^\downarrow:s\}$, and use
$\pi_\Omega$ for the tower version. The primary graph
of~\cite{OpenAI2026} has nonempty feasible profiles as vertices.
Feasibility means occurrence as the profile of a normal expression in
a valid context. A feasible triple $(I,J,K)$ consists of feasible
profiles with $K=\{c\mid\exists a\in I,\, b\in J,\
(a,b,c)\in\mathcal R\}$, where $\mathcal R$ is the specification's
formation relation. Each triple gives a negative edge $I\to K$ and a
positive edge $J\to K$. Strict reverse inclusion of feasible profiles
supplies the remaining positive edges. A positive path uses only positive edges.
The parity of a path counts negative edges modulo two, so a path that
traverses two negative edges can also have even parity. Typed substitution can enlarge
a profile and therefore gives a positive path from the instantiated
profile to the generic one for a sorted type. In particular the
profile of an instantiated codomain reaches the product through its
open codomain.

For the next proposition allow an arbitrary carrier $L$, a map
$\epsilon:L\to\mathrm{Expr}$, a binary application on $L$, and a
set $\mathcal T_T\subseteq L$ with
$n\in\mathcal T_T\Rightarrow\Omega\vdash\epsilon(n):T$. Suppose given
a collection of candidates at each index, all contained in
$\mathcal T_T$, including $\mathcal T_T$ and closed under arbitrary
relative intersections. Require also the mixed product of
Lemma~\ref{lem:mixed-product}, with $\epsilon$ in place of erasure and
application in $L$.

\begin{proposition}[Parametric component interpretation]\label{prop:parametric-components}
Assume finitely many sorts and let $C$ be a strongly connected
component of the primary graph. Fix a context tower $\Omega$ for $P$ and an
algebra $(L,\epsilon)$ satisfying the preceding assumptions. Every
ordinary typed substitution
$\xi:\Gamma\to\Omega$ has a semantic refinement $e$. For each expected
$A$ in $\Gamma$ there is a candidate $R_A(e)$ at $(A\xi)^\downarrow$.
An expected type is a literal sort or an expression sorted in
$\Gamma$. The following properties hold.
\begin{enumerate}
\item Every $e$ has an extension over $x:D$ by each tower term
$q:D\xi$ when $\Gamma\vdash D:s$. Each such extension has underlying
substitution $\xi[x:=q]$. Readings respect conversion of expected
types and are invariant under weakening along extensions.
\item $R_A(e)=\mathcal T_{(A\xi)^\downarrow}$ whenever either
$\pi_\Gamma(A)$ or $\pi_\Omega(A\xi)$ is outside $C$.
\item Suppose $H=\Pi x:D.E$ is sorted and both its generic and
instantiated profiles belong to $C$. If
$h\in\mathcal T_{(H\xi)^\downarrow}$ and
$h\,n\in R_E(e')$ for every $n\in R_D(e)$ and every extension $e'$
by $\epsilon(n)$, then $h\in R_H(e)$.
\item Under the same hypotheses on $H$, if $\Gamma\vdash N:D$,
$\epsilon(n)=N\xi$, $h\in R_H(e)$ and $n\in R_D(e)$, then
\[
                     h\,n\in R_{E[N/x]}(e).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
We adapt the three component constructions of~\cite[Propositions~22, 25 and 34]{OpenAI2026}. The
graph, the typing of substitution images, and the observation keys
are ordinary throughout.

\smallskip\noindent
\emph{Signed components.}
If $C$ contains no closed walk of odd parity, choose signs for its
vertices by the parity of a path from a fixed vertex. A return path
shows that signs are independent of this choice of path. Take the product of the candidate lattices, dualizing coordinates of
negative sign. The Lean vector ranges over raw ordinary type indices.
Coordinates outside the component are read as the upper set. Only
sorted normal products with profile in $C$ have a nonconstant
operator coordinate. At a sorted normal product
$\Pi x:D.E$ in $C$, the operator sends a vector $V$
to~\eqref{eq:mixed-product} with $A=V_D$ and
$\mathcal F(q)=\{V_{(E[q/x])^\downarrow}\}$. At the other indices the
operator returns the upper set. The operation reverses inclusion in
its domain and preserves inclusion in each target. For an in-component
domain the domain edge reverses sign. For an in-component target the
path through the open codomain is positive, and the intermediate
vertex stays in $C$ by strong connectivity. This makes the operator
monotone in the signed order. Its least fixed point supplies the
reading when both profiles are in $C$, with the upper set used
otherwise. The fixed-point equation gives introduction and
specialization. For specialization the coordinate required in the
singleton family is the normal form of $E$ under
$\xi[x:=\epsilon(n)]$, which agrees with $((E[N/x])\xi)^\downarrow$.
If a child has left $C$ at a generic index, an instantiated index in
$C$ would put that child between two vertices of $C$. This justifies
the upper-set cases in the product equation.

\smallskip\noindent
\emph{Components with at most one internal child.}
Suppose that no feasible product triple has all three entries in $C$.
Evaluate the generic normal type recursively in an environment carrying
one Boolean per variable. When either profile is outside $C$, take the
upper set. In the remaining cases a variable-headed expression reads
the top or bottom candidate according to the head's bit, and a sort
reads the upper set. A product reads~\eqref{eq:mixed-product}, taking
for each $q$ the two body readings obtained by extending with $q$ and
either bit. Specialization uses an inclusion. In a product with
profile in $C$, at most one of its two children has profile in $C$.
Following this child gives at most one free head variable on which the
choice of bits can influence the reading. A domain traversal reverses
the inclusion and a codomain traversal preserves it. When substituting
for this variable, choose its bit to give the bottom candidate in
positive position and the top in negative position. The comparison at
the leaf is then valid for every reading of the replacement. Induction
on the open normal type propagates it through the mixed product using
the indicated variance. A traversal ending at a bound variable creates
no free dependency. With this choice, the test for $n$ in the extended
body implies membership in the reading of $E[N/x]$. The reading of the
product quantified over both choices. Introduction follows from that
same quantification over the extensions.

\smallskip\noindent
\emph{Observation components.}
It remains to treat a component with an odd closed walk and an
internal product triple. Write $\mathrm{Ax}(s)=\{t\mid (s,t)\in
\mathcal A\}$. The observation layers form the positive primary
closure of the nonempty $\mathrm{Ax}(s)$ for $\{s\}\in C$. On these
layers keep the positive primary edges and the negative domain edges
of triples all of whose vertices are observation layers. In this
secondary graph a layer $I$ is direct if $(I,J,K)$ is a feasible
triple with $J,K\in C$. A layer is active if it reaches a direct layer.
It is plain if there are paths of both parities to direct layers,
which may be different. At the other active layers the unique parity
specifies a free positive or free negative layer.

We use the graph exclusion theorem
of~\cite[Proposition~59]{OpenAI2026}. Under ordinary weak
normalization it excludes the forbidden configuration in the
secondary graph of $C$. Explicitly, there can be no all-plain
secondary component $D$ with both an internal negative edge and
witnesses $(I,J,K),s$ satisfying $J,K,\{s\}\in D$,
$\mathrm{Ax}(s)\ne\emptyset$ and a primary path from
$\mathrm{Ax}(s)$ to $I$ using only positive edges. Its hypotheses
involve only the ordinary specification and the primary component.
The plain and free observation spaces
of~\cite{OpenAI2026} can therefore be built with base
\[
             \prod_{T\text{ actual}} \operatorname{Cand}(T),
\]
pointed by the family of upper sets. A value may carry a plain
observation, a free positive table or a free negative table available
at a finite level. An environment supplies the ordinary substitution
images and optional values that fit the corresponding actual types.
A fit checks the layer and observation label of the value.
Evaluation of an ordinary typing tree yields both a candidate reading
and the parameter, when present, to pass to dependent expressions.
Storing the typing tree permits product formation and application to
use their typing witnesses in a nonfunctional specification.

Consider the candidate operation at a sorted normal product whose
actual profile is in $C$. Write $D_0$ for the instantiated normal
domain, and $T(q)$ for the normal instantiated codomain at $q$. For
every $\Omega\vdash q:D_0$ and every fitting optional parameter $p$,
evaluate the body in the extended environment and write $B(q,p)$ for
its reading. The tester set is the domain reading when
$\pi_\Omega(D_0)\in C$, and $\mathcal T_{D_0}$ otherwise. Use these
fibers in~\eqref{eq:mixed-product}.
\[
 \mathcal F(q)=
 \begin{cases}
   \{B(q,p)\mid p\text{ fits }D_0\},&
       \Omega\vdash q:D_0,\ \pi_\Omega(T(q))\in C,\\
   \{\mathcal T_{T(q)}\},&
       \Omega\vdash q:D_0,\ \pi_\Omega(T(q))\notin C,\\
   \emptyset,& \text{otherwise}.
 \end{cases}
\]
The equality $T(q)=(E_0[q/x])^\downarrow$, for the instantiated open
normal body $E_0$, follows by ordinary substitution and confluence.
Thus each tested fiber has the required candidate index. In
particular the body readings are defined on all ordinary typed
arguments independently of whether any realizer selects them.

Two coherence checks explain this choice of quantifiers. First, the
ordinary evaluation bounds the observation levels inspected by a
typing tree. Given bounds $F_D,F_E$ for the two subtrees, the
product case uses $1+\max\{k,F_D(k),F_E(k)\}$ for inputs bounded
at level $k$. Two environments with convertible ordinary images and
parameters agreeing to this level must give equal candidate
readings.
The domain induction hypothesis gives the same tester set. In
fibers whose target stays in $C$, the ordinary profile lemma makes an
observable domain a direct layer. At a direct layer a fitting parameter
is plain or free positive, so assigning the same parameter on the two
sides preserves the boundedness required for the body. The body bound
works for every such $q,p$. The displayed fibers agree pointwise,
hence the two products agree by extensionality. Outside $C$ the fiber
is fixed by its index. The bound for an abstraction and the projection
for an application use the ordinary observation tables with the new
base. This gives the uniformity induction on typing trees used in the
reduction and substitution lemmas of the observation construction.

Second, to specialize at $N$, evaluate a typing tree for $N^\downarrow$
and take its parameter $p$. Extend $e$ by the ordinary image $N\xi$
and by $p$. Conversion of these indices also allows the same parameter
to extend $e$ by $N^\downarrow\xi$. The product test applied to the
given $n$ selects the former extension since $\epsilon(n)=N\xi$.
When the actual target stays in $C$, the domain of this substitution,
if observable, is active. Indeed the instantiated target reaches the
open codomain, which reaches the product, and both endpoints belong
to $C$. This establishes the profile condition for semantic
substitution at the freshly bound variable. The normal-syntax
lemma supplies a good reading for the normalized body and, at an
active domain, a good value for the normalized argument. Here goodness
is the inductive typing-tree condition of~\cite[Lemmas~31--33]{OpenAI2026}
that allows evaluation to commute with substitution and subsequent
head reduction. Substitution preserves these conditions, and its
equation identifies the extended body reading with that of
$E^\downarrow[N^\downarrow/x]$. Invariance under ordinary reduction
and conversion gives the reading of $E[N/x]$. When the target is
outside $C$, its upper set is precisely the one certified by the
product test. This proves specialization. Quantification over all
fitting parameters gives introduction. In each construction,
weakening reindexes the ordinary environment, and conversion uses
equality of the normal type indices. For observations one also uses
independence of the reading from the sorting derivation at a normal
type. Literal sorts admit the upper-set reading throughout.
\end{proof}

\section{Transport and strong normalization}\label{sec:marked-transport}

Take $L$ to be the marked terms, with $\epsilon(m)=|m|$ and marked
application. The algebra of Lemma~\ref{lem:mixed-product} satisfies
the hypotheses of Proposition~\ref{prop:parametric-components}. A
marked environment in $\Gamma$ is a pair $(\sigma,e)$ consisting of a
marked typed substitution $\sigma:\Gamma\to\Omega$ and a refinement
$e$ of its pointwise erasure in $|\Gamma|$. Put
$R_A(\sigma,e)=R_{|A|}(e)$. A marked extension by $n$ pairs the
extension of $\sigma$ by $n$ with an ordinary semantic extension of
$e$ by $|n|$. Erasure commutes with substitution and weakening.
Consequently the component laws hold for marked environments, with
candidate index $|A\sigma|^\downarrow$. For specialization use the
ordinary argument $|N|$ and the marked realizer $N\sigma$.
For introduction an arbitrary $n\in R_D(\sigma,e)$ is intrinsically
typed at $\iota(|D\sigma|^\downarrow)$. Converting back to $D\sigma$
makes it a legitimate marked environment extension. In the sequel
we abbreviate the marked environment by $e$ and write $\sigma$ for
its substitution.

Fix $C$ and a set of already treated profiles $U$ with the following
properties. The sets $U,C$ are disjoint, $U$ is closed under
predecessors, each predecessor of $C$ belongs to $U\cup C$, and
$\mathcal G_T=\mathcal T_T$ at every actual type of profile in $U$.
Write $\pi_\Gamma(A)$ for the profile of $|A|$ in $|\Gamma|$ when
the context is marked. Call $e$ \emph{admissible} if for every
variable $x$ with declaration type $B$ weakened to $\Gamma$, its
image $\sigma(x)$ satisfies the corresponding condition
\[
\begin{array}{c|l}
 \pi_\Gamma(B)\in C & \sigma(x)\in R_B(e)\\
 \pi_\Gamma(B)\in U & \mathsf{SN}(\sigma(x))\\
 \pi_\Gamma(B)\notin U\cup C & \sigma(x)\in\mathcal G_{|B\sigma|^\downarrow}.
\end{array}
\]
A tower variable of the requisite type satisfies all three
requirements, by the lower and upper bounds for candidates. An
admissible environment therefore admits such a variable extension at
every sorted domain.

\begin{lemma}[Transport of normalizing terms]\label{lem:marked-transport}
Let $\Gamma\vdash_\kappa M:A$, let $M$ be strongly normalizing, and
let $e$ be admissible. Then $M\sigma\in R_A(e)$. Moreover, if $M$ is
variable-headed and $\pi_\Gamma(A)\notin C$, then
$M\sigma\in\mathcal G_{|A\sigma|^\downarrow}$.
\end{lemma}
\begin{proof}
Use induction with hypotheses for the one-step reducts and proper
subterms of $M$, quantified over context, type and admissible
environment. This induction follows from accessibility for reduction
and structural induction over subterms, since a step in a subterm
lifts to a step from the whole expression. Generation, subject
reduction, and conversion of readings allow the proof to use the
type furnished by the outer constructor.

For a variable use admissibility. In its $U$ case the actual profile
remains in $U$ under typed substitution, so top membership obtained
from typing and strong normalization gives ground membership. In the
third case ground membership gives candidate membership. Sorts and
products have a sort as their generated type, where the two bounds
coincide. For a product, the domain after substitution is strongly
normalizing by induction. For the open body, extend with a tower
variable and apply the body induction hypothesis. Strong normalization
of the open substituted body follows by reflection along instantiation
with this variable, since substitution preserves each reduction step.

For a lambda abstraction the same open-body argument gives strong
normalization of its substituted body. Together with normalization
of the annotation it gives membership in the top at the product.
When either product profile is outside $C$, this is the reading.
Otherwise test an arbitrary $n\in R_D(e)$ and any extension by $n$.
The generic domain profile is a predecessor of the product, so it is
in $U\cup C$. In the first case $n$ is strongly normalizing by the
candidate upper bound, and in the second it has the required domain
membership. Weakening preserves the old requirements. The extension
is thus admissible, and the induction hypothesis on the body gives
the candidate membership of the $\beta$-contractum. Typed head
expansion gives membership of the application, as required by product
introduction.

A well-typed application is either variable-headed, a $\beta$-redex
followed by a spine, or a $\mathsf{keep}$ expression followed
by a spine. Indeed peeling off applications terminates, and generation
excludes sorts and products as function heads. For a variable-headed
$f\,a$, apply induction to $f$ and $a$. If both profiles of the
function's product type are in $C$, specialization gives the required
reading of $f\sigma\,(a\sigma)$. If the generic result is outside
$C$, it precedes that product through its open codomain, hence lies
in $U$. The processed equality at the actual result gives the
additional ground conclusion. If only the actual product has left
$C$, it belongs to $U$, and the upper bound on $f\sigma$ gives ground
membership there. If the generic product is outside $C$, the stronger
induction hypothesis on the neutral $f$ gives its ground membership
directly. In both cases apply~\eqref{eq:marked-ground-app}.

For a $\beta$-redex followed by a spine the head contractum is a
one-step reduct of the whole expression. Its induction hypothesis
gives membership at the result type. The proper subterms supply
normalization of the substituted annotation, open body, argument, and
spine entries, so candidate head expansion applies. Finally, for
$\mathsf{keep}(F,N)\,\vec a$ the reduct $F\,\vec a$ supplies the
required contractum membership. Intrinsic generation types the
discarded subterm $N$ in the original context. The proper-subterm
hypothesis therefore gives $\mathsf{SN}(N\sigma)$, exactly the
remaining premise of $\kappa$-expansion. Neither redex spine is
variable-headed.
\end{proof}

\begin{lemma}[Component advance]\label{lem:marked-advance}
Under the above conditions on $U,C$, one has
$\mathcal G_T=\mathcal T_T$ at every actual type with profile in $C$.
\end{lemma}
\begin{proof}
Let $h\in\mathcal T_T$ and fix an arbitrary stack tested at $T$. A
literal sort admits only the empty stack. Otherwise take a common
finite tower stage witnessing typing of $T$, $h$ and every stack entry
at its prescribed type, using the maximum of their stage indices.
Realize the identity of this stage in the tower, with the reindexing
of its variables. Every semantic refinement of this substitution is
admissible since its images are variables. Apply
Lemma~\ref{lem:marked-transport} to $h$ in this environment to obtain
its candidate membership.

Run down the stack, maintaining candidate membership of the applied
prefix at the normalized current type. At a product in $C$, transport
the next argument using the same identity environment. Its strong
normalization is part of the definition of a tested stack. The stage
is valid, so the product profile in the stage agrees with its tower
profile. Specialization gives the next prefix, and conversion replaces
the result type by its ordinary normal index. The new profile reaches
the old one and hence belongs to $U\cup C$. If it is in $U$, the
candidate upper bound and $\mathcal T=\mathcal G$ there give strong
normalization against the entire remaining stack. At the empty stack
the current candidate upper bound suffices. In this induction
transport is applied to $h$ and to the individual arguments, each of
which was known to be strongly normalizing before the argument began.
\end{proof}

\begin{theorem}[Normalization of the intrinsic marked extension]\label{thm:marked-global}
For every specification $P$, system-wide weak normalization of ordinary
$\beta$-reduction implies system-wide strong normalization of marked
$\beta\kappa$-reduction in $P^{\kappa}$.
\end{theorem}
\begin{proof}
First let the sorts be finite. Order the components of the finite
profile graph by reachability. Before treating a component $C$, its
predecessors outside $C$ have smaller rank. The components of smaller
rank supply $U$ in Lemma~\ref{lem:marked-advance}. Induction gives
$\mathcal G_T=\mathcal T_T$ at all sorted normal types, and the
equality at a literal sort follows from the empty-stack calculation.

It follows that if $\Gamma\vdash_\kappa f:\Pi x:D.E$ and
$\Gamma\vdash_\kappa a:D$, then strong normalization of $f$ and of
$a$ implies strong normalization of $f\,a$. To see this, map the
context variables to tower variables of their declared types, using
conversion at each extension. This renaming preserves strong
normalization. The renamed $f$ lies in $\mathcal T$ at the normalized
erased product, hence in $\mathcal G$, and the renamed $a$ lies in
$\mathcal T$ at the normalized domain. The one-element stack now gives
strong normalization of the renamed application. Each reduction step
lifts through renaming, so the result reflects to $f\,a$. A tower can
be chosen whenever a judgement is being considered, since each
typing derivation uses an axiom $s:t$, which seeds the tower
construction. Structural induction on a typed subject
finishes the proof. At a lambda or product use the induction
hypotheses on its two typed components. At a keep expression use
normalization of both components and the head projection. At an
application use the closure just proved. Regularity extends the result
from subjects to expressions occurring as types, including terminal
sorts.

Now let the sorts be arbitrary. Any particular marked typing
derivation uses only finitely many axioms and formation triples.
Record them by induction over the derivation, taking the union at
branching rules, in particular at the keep rule. Take $S_0$ to be
the finite set of sorts in these recorded entries. Some axiom is
used, so choose $s_0\in S_0$. Map ambient sorts to $S_0$ identically
on $S_0$ and to $s_0$ elsewhere. This gives the mapped derivation in
the induced specification on $S_0$. Indeed all used specification
premises are preserved, and mapping sorts commutes with substitution,
conversion and both marked head rules. The induced ordinary
specification inherits weak normalization: embed a legal term in $P$,
normalize there, and map the normalizing path back along the sort
retraction. Relabelling sorts preserves ordinary normal forms, since
redex shape is independent of the sort names. Thus the mapped
marked subject is strongly normalizing by the finite case. Every
marked step from the original subject maps to a marked step, including
steps in a discarded argument, so strong normalization reflects along
this map. Apply regularity as in the finite case.
\end{proof}

Conversely the ordinary embedding preserves typing, and it maps every
ordinary $\beta$-step to a marked $\beta$-step. Marked strong
normalization therefore implies ordinary strong normalization on legal
terms, and hence ordinary weak normalization.

%% file: discussion.tex
\section{The historical implication and its scope}\label{sec:conclusions}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Apply Theorem~\ref{thm:marked-global} to the underlying specification and then Corollary~\ref{cor:transfer} to the resulting binary normalization theorem. For the strong-to-strong statement, ordinary accessibility implies ordinary weak normalization. Indeed, induction on an accessibility proof either stops at a normal term or extends the path by a chosen successor. The variable-class lifting of Section~\ref{sec:name-classes} gives the same implication when both systems are presented with the historical name stocks.
\end{proof}
The converse for the applicative system follows by embedding ordinary expressions without K. Ordinary typing, valid contexts and each ordinary step are preserved, so restricting historical accessibility gives ordinary accessibility. Thus the three system-wide properties
\[
   \WN_\beta(P),\qquad \SN_\beta(P),\qquad
   \SN_{\beta\kappa}(\Kraw)
\]
hold for exactly the same specifications. In this display the forward implication for the marked extension is where our proof uses the candidate construction. Barthe's earlier reduction from the ordinary conjecture already gives the functional case once ordinary normalization is known~\cite{Barthe1998,OpenAI2026}.

\paragraph{A specification with no product rules.}
Take three distinct sorts $s,t,u$, two axioms $s:t$ and $s:u$, and no product rules. Every ordinary legal expression is a variable or a sort. Prove this simultaneously on subjects and types by induction over typing: the product rule has no instances, abstraction would require a product as a typed subject, application would require one as a type, and conversion obtains its new type as a subject of its second premise. The other rules preserve the assertion. Nevertheless $\keepop(s,s):t$ is legal in the empty context and takes a genuine $\kappa$-step to $s$. A translation into legal ordinary terms of this same specification cannot simulate every marked step by a nonempty sequence of ordinary steps. This explains why the raw combinator in Lemma~\ref{lem:convbridge} transfers equality without supplying a type-preserving normalization proof.

\paragraph{Explicit substitution.}
Bloo proved preservation and reflection of strong normalization for extensions of a PTS with explicit substitutions~\cite[Thms.~2.18 and 4.8]{Bloo2001}. A projection can be represented by garbage collection: translate $\keepop(m,n)$ to $m'\langle z:=n'\rangle$ with $z$ fresh, using primes for translated terms. For a strict simulation one would need to commute this translation with an ordinary $\beta$-step into a mark. For example, choose an atomic simple type $A$ and distinct variables $y,a:A$, $g:A\to A$. Consider
\[
 (\lambda x:A.\keepop(y,g\,x))\,a
   \longrightarrow_{\beta} \keepop(y,g\,a).
\]
The explicit head step in the proposed translation gives
$(y\langle z:=g\,x\rangle)\langle x:=a\rangle$.
The target translation is $y\langle z:=g\,a\rangle$. In the rules of~\cite[Def.~2.6]{Bloo2001}, there is no substitution-composition step that pushes the outer substitution into the argument of the inner one. The variables and $g\,x$ are normal. Collecting the inner substitution loses $g$; collecting it before the head step also loses $g$. No remaining rule can reintroduce this free variable. Thus the proposed translation misses this source step even up to alpha-conversion. This example concerns this particular translation. For a related choice of translation, Esp\'irito Santo, Kesner and Peyrot exhibit a loss of computation at a vacuous binder in a calculus of generalized applications. They give a different translation into explicit substitutions that both preserves and reflects strong normalization~\cite[Example~5.1 and Theorem~5.11]{EspiritoEtAl2024}.

\paragraph{Other forms of annotation.}
Barthe, Hatcliff and S{\o}rensen give an induction principle relating ordinary expressions to systems with extra structure~\cite{BHS2001IP}. The focused PTS sequent calculi of Lengrand, Dyckhoff and McKinna~\cite[\S5]{LDM2011} include lists of arguments and explicit substitutions, and their normalization results relate their own reductions to the ordinary PTS. The K-extension has a different introduction rule: it may retain any independently typed second argument. Its normalization proof needs to cover every choice of reduction in that argument. It does not require a translation of sequent derivations.

\subsection*{Formal verification and availability}
Two recent developments provide points of comparison for the formalization. Urciuoli~\cite{Urciuoli2026} mechanizes subject reduction for pure type systems in Agda and derives consistency for an impredicative subclass under a normalization assumption. Pradhan, Vick, Fang and Kwan~\cite{PradhanEtAl2026} give a Lean development of weak-to-strong normalization for the ordinary PTS syntax with $\beta\eta$-conversion. The additional reduction studied here acts on an independently typed argument of a new constant.

Version~1.0.0 of the Lean formalization and reproducibility code is archived on Zenodo~\cite{Villatoro2026K} (\doi{10.5281/zenodo.24658978}) and is also available from \href{https://github.com/FrancisRVillatoro/pts-k-normalization/tree/v1.0.0}{the corresponding GitHub tag}. It records the Lean~4.34.1 toolchain, pinned dependency revisions, verification script and audit output. The ordinary PTS definitions, metatheory and profile exclusion theorem come from the Lean development accompanying~\cite{OpenAI2026}. The table locates the declarations for the generalized component construction, marked transport and historical rules.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.45\linewidth}>{\raggedright\arraybackslash}p{0.49\linewidth}@{}}
\toprule
Formal statement & Module and declaration\\
\midrule
Parametric component construction & \texttt{E4.Parametric.Parametrization}, \texttt{componentInterface\_exists}\\
Transport of strongly normalizing terms & \texttt{E4.Transport}, \texttt{sn\_fundamental}\\
Passage to all profiles & \texttt{E4.Advance}, \texttt{all\_ground\_eq\_top}\\
Strong normalization of binary marks & \texttt{E4.Normalization}, \texttt{systemSN\_of\_originalWN}\\
Recognition and step reflection & \texttt{E4.HistoricalSyntax}, \texttt{decode?\_eq\_some\_iff}, \texttt{reflect\_step}\\
Typing and transfer & \texttt{E4.HistoricalTyping}, \texttt{Judgment.realizes}, \texttt{kConjecture}\\
Historical theorem with name stocks & \texttt{E4.HistoricalNames}, \texttt{bartheKConjecture}\\
\bottomrule
\end{tabular}
\end{center}

From the root of the companion package, run
\begin{verbatim}
python3 Audit/validate_historical.py
\end{verbatim}
The script checks the dependency revisions, compiles the local import closure into a fresh object directory, inspects the transitive axiom dependencies of the audited declarations, and replays the historical modules with Lean's \texttt{leanchecker}. The audit permits \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The checker requires neither an axiom for the K-conjecture nor a user-supplied normalization proof for the marked calculus.

\section*{Funding}
\begingroup\raggedright\exhyphenpenalty=10000
This work was supported by the Universidad de M\'alaga, Spain, through project PRO-B4-2026-011 of its Plan Propio de Investigaci\'on, Transferencia y Divulgaci\'on Cient\'ifica.
\par\endgroup

\section*{Acknowledgements}
OpenAI's ChatGPT and Codex assisted in developing the mathematical arguments, writing and debugging the Lean proofs, and drafting and revising the exposition. The ordinary mathematical result and the formal infrastructure reused from OpenAI are cited in their own right.